\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Bondarko's odd-torsion conjecture: the compact motivic kernel, real tests and polynomial maps of SL2}}
\newtheorem{theorem}{Theorem}\newtheorem{lemma}[theorem]{Lemma}\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\SH}{\mathrm{SH}}\newcommand{\Sp}{\mathrm{Sp}}\newcommand{\Z}{\mathbb Z}\newcommand{\Q}{\mathbb Q}\newcommand{\one}{\mathbf1}
\DeclareMathOperator{\Sper}{Sper}
\microtypesetup{expansion=false}
\allowdisplaybreaks[2]

\title[Bondarko's odd-torsion conjecture]{Bondarko's odd-torsion conjecture: the compact motivic kernel, real tests and polynomial maps of $\mathrm{SL}_2$}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{21 December 2026}

\begin{document}
\begin{abstract}
Let $k$ be a perfect field and let $\Lambda\subseteq\Q$ be a localization of the integers in which $2$ is not a unit. Every compact $\Lambda$-linear motivic spectrum with zero Voevodsky motive is annihilated by one odd integer. This proves the prediction in Bondarko's Remark 2.1.2(4). More precisely the kernel is equivalent to the category of spectral sheaves on the space of orderings of $k$ that are constant on a finite clopen partition with finite odd-torsion $\Lambda$-spectra as values. For an arbitrary localization, the same description uses all finite localized spectra on the clopen pieces when $2$ is inverted. On compact localized spectra the motive detects equivalences precisely when $k$ is nonorderable or the coefficients are $\Z_{(2)}$. For a map inducing an isomorphism on $\Lambda$-motives, each odd annihilator of its cofiber gives a two-sided inverse up to that same integer. Over every finite-dimensional noetherian $\Q$-scheme $B$, one odd integer also annihilates each compact $E$ for which $H\Lambda_B\wedge E=0$. 

Explicit polynomial self-maps of $\mathrm{SL}_2$ generate the entire kernel by cofibers and retracts. Over every perfect field, the necessary and sufficient real tests are dense sets of orderings chosen separately at each uninverted odd prime. Each failure has a polynomial witness. We realize every Grothendieck--Witt degree in characteristic different from two. Over a number field with real places, a single map inducing the identity on motives realizes any prescribed odd real degrees, with least polynomial degree equal to their largest absolute value.
\end{abstract}
\maketitle
\advance\abovedisplayskip by -1pt
\advance\belowdisplayskip by -1pt

\tableofcontents

\begin{center}
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{.25\textwidth}>{\raggedright\arraybackslash}X>{\raggedleft\arraybackslash}p{.13\textwidth}@{}}
\toprule
\textbf{Hypotheses} & \textbf{Conclusion} & \textbf{Proof}\\
\midrule
Perfect field & Compact kernel and odd annihilation when $2$ is a nonunit & \ref{th:kernel}\\
Real tests & Density at each prime and polynomial witnesses & \ref{cor:tests}, \ref{th:clopen}\\
Noetherian $\Q$-base & Odd annihilation in finite dimension & \ref{cor:base}\\
Characteristic $\ne2$ & Polynomial representatives of all degrees & \ref{cor:words}\\
Number field & Prescribed winding numbers with optimal degree & \ref{th:wind}\\
\bottomrule
\end{tabularx}
\end{center}
Let $\SH^c(k)_\Lambda$ denote the compact objects in the coefficient-localized stable motivic homotopy category. Write $M$ for the usual functor to Voevodsky motives with the same coefficients. A spectrum is annihilated by $n$ if $n$ times its identity map is zero. The space $X=\Sper k$ of orderings with its Harrison topology is a compact Hausdorff space with a basis of clopen subsets. It is empty for a nonorderable field. A finite $\Lambda$-spectrum means a compact object in ordinary $\Lambda$-local spectra.
\Needspace{13\baselineskip}
\begin{theorem}\label{th:kernel}
Let $k$ be perfect, let $S$ be any set of primes, and put $\Lambda=\Z[S^{-1}]$. A compact spectrum $E$ has zero motive if and only if $\rho_E:E\to E\wedge\mathbb G_m$ is an equivalence, where $\rho$ is the additive inverse of the class of $-1$. Real étale realization identifies $\ker(M|_{\SH^c(k)_\Lambda})$ fully faithfully with the following full category of spectral sheaves on $X$. An object is constant on each piece of some finite clopen partition, with finite $\Lambda$-spectrum as value. Each value must admit multiplication by two as an equivalence. If $2\notin S$, this condition means that each value is annihilated by an odd integer, and one odd integer annihilates the original motivic spectrum. If $2\in S$ all finite $\Lambda$-spectra are allowed.
\end{theorem}
For a number field the space $X$ is the finite discrete set of real places. The kernel with integral coefficients is therefore one copy of finite spectra of odd torsion at each real place. Infinite 2-cohomological dimension of an orderable field creates no restriction on the statement.

\begin{center}\small\begin{tabularx}{\linewidth}{@{}lX@{}}\toprule
\textbf{Result} & \textbf{Consequence}\\\midrule
Bondarko, Corollary 2.3.2 & The cone of doubling vanishes. Restriction to $k(i)$ vanishes.\\
Finite étale transfer & The trace of $k(i)/k$ kills the spectrum and places it in the minus summand.\\
Bachmann, real étale localization & Localizing at $\rho$ in the original coefficient category preserves compactness. The resulting stalks are finite spectra over $\Lambda$.\\\bottomrule\end{tabularx}\end{center}

\section{From motivic conservativity to finite spectra}
Bondarko proved conservativity for compact objects over nonorderable perfect fields, and for compact objects of 2-power torsion over all perfect fields \cite[Cor.~2.3.2]{Bon}. He observed that an object of the compact kernel must be uniquely 2-divisible and conjectured odd torsion for $2\notin S$ \cite[Rem.~2.1.2(4)]{Bon}. Bachmann proved conservativity with real motives under finite virtual 2-cohomological dimension. He also noted the compact extension by passage to a filtered union of fields \cite[Conservativity Theorem II and the following discussion]{BacCon}. Corollary~\ref{cor:tests} gives a necessary and sufficient prime-by-prime version over every perfect field. Compactness enters twice, first for the real stalks and then to obtain a single annihilator.

Suppose $M(E)=0$. If $k$ is nonorderable Bondarko gives $E=0$. Otherwise $k$ has characteristic zero. The cofiber $E/2$ is compact, has zero motive and is killed by four: it is the smash of $E$ with the mod-two Moore spectrum, whose identity is killed by four by its cofiber sequence. Hence $E/2=0$ by Bondarko. For the finite étale map $p:\operatorname{Spec}k(i)\to\operatorname{Spec}k$, $p^*E$ is compact and has zero motive, so $p^*E=0$. The motivic degree of this extension is its trace form \cite{Hoy}. In the basis $1,i$ this is the hyperbolic plane
\[
 h=\langle2\rangle+\langle-2\rangle
   =\langle1\rangle+\langle-1\rangle\in GW(k).
\]
The corresponding endomorphism of $E$ factors through $E\wedge p_\sharp\one=p_\sharp p^*E$, by finite étale transfer and the projection formula. Thus $hE=0$. Since $2$ acts invertibly, the idempotent $h/2$ acts by zero. Its complementary summand in $\SH(k)[1/2]$ is precisely the $\rho$-local category \cite[proof of Prop.~40]{BacReal}. Equivalently $\eta[-1]=\langle-1\rangle-1$ acts by $-2$ on $E$. We have proved that $E$ is already $\rho$-local in the original $\Lambda$-linear category.

Conversely, every compact spectrum lies in a Tate twist of the effective subcategory since the Tate twists of smooth suspension spectra compactly generate and the effective subcategories are nested. If $\rho_E$ is invertible, the isomorphisms $E\simeq E\wedge\mathbb G_m^{\wedge j}$ for $j\geq 0$ then place $E$ in every effective Tate twist. Thus $E$ is infinitely effective. If $k$ has characteristic zero or its positive characteristic is inverted in $\Lambda$, Bondarko's infinite-effectivity theorem for compact spectra gives $M(E)=0$ \cite[Thm.~3.1.1(III.1)]{Bon}. In the remaining case $k$ has positive characteristic, so $X$ is empty and $\SH(k)_\Lambda[\rho^{-1}]=0$ by \cite[Thm.~35]{BacReal}.

\begin{lemma}\label{lem:stone}
For a Stone space $X$, the compact objects of sheaves of $\Lambda$-spectra are the objects constant on finitely many clopen pieces with finite $\Lambda$-spectrum values.
\end{lemma}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,every node/.style={font=\small}]

\node (x) at (0,1.7) {$X=U\sqcup V$};
\node (u) at (-2.35,.8) {$U:\ E_U$}; \node (v) at (2.35,.8) {$V:\ E_V$};
\draw (x)--(u);\draw (x)--(v);
\node (a) at (-2.35,-.1) {$3\,\mathrm{id}_{E_U}=0$};
\node (b) at (2.35,-.1) {$5\,\mathrm{id}_{E_V}=0$};
\draw[->] (u)--(a);\draw[->] (v)--(b);
\end{tikzpicture}
\caption{A clopen partition makes the passage from stalkwise annihilation to one integer explicit. In this two-piece example multiplication by 15 vanishes on both restrictions, so it vanishes on their glued object. A finite refinement gives the same argument for any number of pieces.}\label{fig:clopen}
\end{figure}

\begin{proof}
Use the site of clopens with covers by finite disjoint partitions. Its sheaves are precisely functors taking finite disjoint unions to products. This description applies also to hypercomplete sheaves: the clopen sections have homotopy dimension zero, since every cover refines to a disjoint cover (equivalently the section of any locally nonempty sheaf can be chosen on the pieces). Filtered colimits are computed on clopens. The unit extended by zero on a clopen $U$ is compact since mapping out evaluates at $U$. Their shifts generate, as vanishing on every clopen detects zero. Compact objects are their thick closure. For a constant sheaf with value $B$, its sections on $U$ are the filtered colimit of $\prod_{P\in\mathcal P}B$ over finite clopen partitions $\mathcal P$ of $U$; this is the sheafification of the constant presheaf on the clopen site. A map out of a finite constant value is therefore constant on a finite refinement in the homotopy category. Cofibers and retracts of the indicated piecewise constant objects have the same property: refine until the map or idempotent is constant and take its cofiber or image on each piece. Conversely a finite spectrum is a retract of a finite cell spectrum, giving the other inclusion.
\end{proof}

By Bachmann's integral equivalence \cite[Thm.~35]{BacReal},
\[
           \SH(k)_\Lambda[\rho^{-1}]\simeq
                    \operatorname{Shv}(X,\Sp_\Lambda).
\]
Here one also uses the identification of the small real étale topos with sheaves on the real spectrum. Inverting $\rho$ preserves compact objects: its fully faithful right adjoint preserves filtered colimits, since local objects are specified by the invertibility of the map induced by $\rho$ between invertible-sphere shifts. The same result follows by presenting the localization by the telescopes of those shifts. In applying this fact to $E$ we use $\Lambda$ on both sides. Localizing the entire category at 2 before this step would lose the finiteness information at 2 needed below.

By the lemma, the image of $E$ has finitely many finite values $T$. Suppose $2\notin S$. Each $H_j(T;\Lambda)$ is finitely generated over the localization PID $\Lambda$ and multiplication by two is invertible. Its free rank vanishes, since $\Lambda/2\ne0$. Hence $T_\Q=0$ by rational stable homotopy theory. The identity of a compact spectrum which vanishes on rationalizing is annihilated by an integer: mapping out of $T$ commutes with the filtered rationalization of $T$. Remove the 2-part using invertibility of doubling. The product of these finitely many odd annihilators kills the whole sheaf and, by full faithfulness on local objects, $E$ itself. This settles the odd-torsion assertion.

\section{All objects in the kernel and all real tests}
To prove essential surjectivity, let $T$ be a finite $\Lambda$-spectrum with 2 invertible. Its image under the constant-spectrum functor $\Sp_\Lambda\to\SH(k)_\Lambda$ is compact (the functor takes finite cells to finite cells and preserves retracts). Project to $1-h/2$ on this object. Under $M$, every one-dimensional quadratic degree acts by its rank, so the resulting summand has zero motive. Real étale realization sends it to the constant sheaf $T$: the constant-spectrum functor takes the unit to the unit and the signature of $h$ is zero. In the real étale category the action of $\langle a\rangle$ on this constant value is the sign of $a$ at the ordering. This follows either from the quadratic degree of multiplication by $a$ on the Thom line or from total signature in the minus category \cite{BacReal}. Thus the commuting idempotents $(1\pm\langle a\rangle)/2$ cut out the two sign clopens. Boolean combinations of sign clopens give all clopens by compactness. Their idempotents split on the original compact object, so every extension by zero of $T$ on a clopen belongs to the image. Finite direct sums prove Theorem~\ref{th:kernel}.

\subsection*{Which coefficients give conservativity?}\hypertarget{coeff:conservative}{}
For a perfect field $k$ and $\Lambda=\Z[S^{-1}]$, Theorem~\ref{th:kernel} gives
\[
 M\text{ detects equivalences between compact }\Lambda\text{-spectra}
 \quad\Longleftrightarrow\quad
 \Sper k=\varnothing\quad\text{or}\quad\Lambda=\Z_{(2)} .
\]
Here $\Z_{(2)}$ inverts every odd integer. The criterion follows by applying the theorem to a cofiber. An empty ordering space has zero kernel. With $\Z_{(2)}$ coefficients the odd annihilator acts invertibly. To see necessity over an orderable field, if $2$ is invertible in $\Lambda$, the summand $1-h/2$ of the compact $\Lambda$-local unit has zero motive and sphere stalk at each ordering. If $2$ is a nonunit and an odd prime $p$ is also uninverted, use the same summand of the cofiber of $p$ on the unit. This cofiber admits division by two since its identity is killed by $p^2$, and its minus summand has nonzero Moore stalk at each ordering. Both witnesses are compact in the indicated coefficient category.

\begin{corollary}\label{cor:tests}
Let $k$ be perfect and $2\notin S$. For each odd prime $p\notin S$ choose any set $A_p$ of orderings of $k$. On maps of compact $\Lambda$-motivic spectra the ordinary motive together with the mod-$p$ homology of the real étale stalks at $A_p$ detects equivalences if and only if each $A_p$ is dense in $X$.
\end{corollary}
\begin{proof}
Apply the theorem to the cofiber after testing its motive. A nonzero finite odd-torsion $\Lambda$-spectrum has nonzero mod-$p$ homology for some $p\notin S$, by finite generation and the stable Hurewicz theorem in the first nonzero degree. It is present on a nonempty clopen and is detected on a dense set. Conversely if the closure of $A_p$ misses a nonempty clopen, place a mod-$p$ Moore spectrum on that clopen. It is invisible to all the listed tests and its motive vanishes.
\end{proof}
Over a number field, omitting one real-place--odd-prime pair from this criterion permits a nonzero cofiber.

If $2\in S$ and $\Lambda\ne\Q$, the same prime-by-prime criterion holds. Indeed a nonzero finite stalk with nonzero rational homology is detected at every noninverted prime by finite generation and universal coefficients. A rationally zero stalk is treated as above. For $\Lambda=\Q$ the criterion is density of the orderings tested by rational homology, with necessity witnessed by a rational sphere on a missed clopen.

For a compact motive equivalence $f:P\to Q$ with cofiber $D$, let $m$ be any odd annihilator of $\mathrm{id}_D$. Then one map $g:Q\to P$ satisfies $gf=m\,\mathrm{id}_P$ and $fg=m\,\mathrm{id}_Q$. To see why the same $m$ works on both sides, rotate $f$ to the cofiber arrow $j:Q\to D$ in the stable arrow category. Its endomorphism spectrum is the homotopy pullback of $\operatorname{End}(Q)$ and $\operatorname{End}(D)$ over $\operatorname{Map}(Q,D)$. The fiber over zero of the projection to $\operatorname{End}(D)$ is therefore $\operatorname{Map}(Q,\operatorname{fib}j)=\operatorname{Map}(Q,P)$. Under inverse rotation its map to $\operatorname{End}(f)$ sends $g$ to the square with components $gf$ and $fg$. A nullhomotopy of $m\,\mathrm{id}_D$ now lifts the scalar square on $f$ to this fiber.

\section{An odd annihilator over a base scheme}
\begin{corollary}\label{cor:base}
Let $B$ be a finite-dimensional noetherian $\Q$-scheme, let $2\notin S$, and let $E\in\SH(B)_\Lambda$ be compact. Write $H\Lambda_B$ for the pullback of the motivic Eilenberg--Mac Lane spectrum $H\Lambda_{\Q}$ along the structure map. The following are equivalent:
\[
  H\Lambda_B\wedge E=0,\qquad
  \rho_E:E\longrightarrow E\wedge\mathbb G_m\ \text{is an equivalence}.
\]
Under either condition, one odd integer annihilates $\operatorname{id}_E$ over $B$. In particular, the free $H\Z_{(2),B}$-module functor is conservative on compact objects of $\SH(B)_{\Z_{(2)}}$.
\end{corollary}
\begin{proof}
The free $H\Lambda_B$-module on $E$ has underlying spectrum $H\Lambda_B\wedge E$. For any $x\in B$ let $i_x:\operatorname{Spec}\kappa(x)\to B$ denote the canonical map. The field base-change theorem for motivic cohomology identifies $i_x^*H\Lambda_B$ with $H\Lambda_{\kappa(x)}$ \cite[Lem.~8.23]{Spi}. Over this characteristic-zero residue field, the free module functor agrees with passage to Voevodsky motives by the comparison of R\"ondigs and \O stv\ae r \cite{RO}, followed by coefficient localization. Pullback $i_x^*$ preserves the usual compact generators, hence all compact objects.

The family of pullbacks $i_x^*$ is jointly conservative on $\SH(B)$ \cite[Lem.~2.4]{DFKJ}, and hence on its coefficient localization, by viewing coefficient-local spectra as objects of $\SH(B)$. Both displayed conditions can therefore be tested over the residue fields, where Theorem~\ref{th:kernel} identifies them. Under either condition every fibre of $E$ is annihilated by an odd integer. Thus $E\otimes\Q=0$ and multiplication by $2$ on $E$ is invertible, again by joint conservativity. Since rationalization is a filtered colimit under integer multiplication, compactness implies $n\operatorname{id}_E=0$ for some positive $n$. Invertibility of $2$ removes all factors of two.
\end{proof}

\section{Polynomial maps of one split matrix group}
Put $D_a=\operatorname{diag}(a,1)$ for $a\in k^\times$. For an odd positive integer $d$ define the regular pointed self-map
\begin{equation}
 F_{a,d}:\mathrm{SL}_2\longrightarrow\mathrm{SL}_2,\qquad
 g\longmapsto g^{(d+1)/2}(D_agD_a^{-1})^{(1-d)/2}.
 \label{eq:word}
\end{equation}
Inverse powers are polynomial on determinant-one matrices. Taking $a=-1$ defines these maps over the integers.
\begin{theorem}\label{th:sl}
For $\operatorname{char}k\ne2$ the reduced stable motivic degree of $F_{a,d}$ is
\begin{equation}\label{eq:gw}
 \deg^{\mathbb A^1}(F_{a,d})
   = \tfrac{d+1}{2}\langle1\rangle
      +\tfrac{1-d}{2}\langle a\rangle\quad\text{in }GW(k).
\end{equation}
The map induces the identity on its ordinary integral motive and is an equivalence in the unstable étale $\mathbb A^1$-homotopy category. Its degree at an ordering is $d$ if $a<0$ and one if $a>0$. For every perfect $k$ and $2\notin S$, the cofibers of the maps induced on suspension spectra by
\[
                  F_{-1,p},\qquad p\text{ an odd prime outside }S,
\]
generate the entire kernel in Theorem~\ref{th:kernel} as a thick subcategory. The same assertions on the motive and étale equivalence for these maps hold in positive characteristic. Over an orderable field with infinitely many such primes no finite collection of compact objects generates the kernel even as a thick tensor ideal.
\end{theorem}
\begin{proof}
First-column projection identifies the pointed $\mathbb A^1$-homotopy type of $\mathrm{SL}_2$ with $(\mathbb A^2-0,(1,0))$, since it is a Zariski locally trivial affine-line bundle. This punctured plane is the motivic sphere $S^1\wedge\mathbb G_m^{\wedge 2}$. Conjugation by $D_a$ acts on the first column by $(x,y)\mapsto(x,a^{-1}y)$. The cofiber sequence for the origin in $\mathbb A^2$ identifies the simplicial suspension of this action with the Thom action of $\operatorname{diag}(1,a^{-1})$. Its degree is $\langle a^{-1}\rangle=\langle a\rangle$ by Morel's identification of the endomorphisms of the motivic sphere with $GW(k)$ \cite[(1.2), Lem.~5.1]{Hoy}.

Because the source is a simplicial suspension and the target is a pointed group, the operation on pointed homotopy classes defined by pointwise multiplication agrees with that defined by the suspension pinch map. Indeed the two operations have the same unit and satisfy the interchange law. Stabilization takes the pinch operation to addition, and inverse powers give additive negatives. Formula~\eqref{eq:gw} follows. The section at the identity splits the motive into the constants and its reduced Tate summand $\Z(2)[3]$, by the same affine-bundle identification and purity. Passage to motives takes the displayed degree to its rank, which is one, and pointedness preserves the splitting. Its signature at an ordering is $d$ or one according to the indicated sign of $a$. In the real étale category $\mathbb G_m\simeq\one$ stably, so the real stalk of the reduced source is the ordinary circle spectrum, with the degree just computed.

Over $k(\sqrt a)$, conjugation by $D_a$ is conjugation by the determinant-one matrix $D_a/\sqrt a$. This matrix is a product of elementary matrices. Scaling their entries by an affine parameter gives an $\mathbb A^1$-path from the identity to that matrix, and hence a pointed $\mathbb A^1$-homotopy from \eqref{eq:word} to the identity. A finite étale covering detects equivalences in the étale motivic category. When $a=-1$ in characteristic two, $D_a$ is the identity and the word is the identity itself.

For $a=-1,d=p$ this gives the suspension of the constant mod-$p$ Moore spectrum on all of $X$. Its extension by zero to any clopen is a direct summand in the kernel by Theorem~\ref{th:kernel}. Every finite $p$-primary spectrum $T$ lies in the thick subcategory generated by the Moore spectrum: some $p^b$ annihilates $T$, so $T$ is a retract of $T\wedge S/p^b$; $S/p^b$ is built from $S/p$ by successive cofiber sequences, and smashing with a finite spectrum preserves this thick subcategory by finite cell induction. Finite odd-torsion spectra split as finite sums of their primary parts. Apply the finite-partition description to finish. Finally finitely many compact objects of the kernel are annihilated at all but finitely many coefficient primes. This constraint persists under cofibers, retracts and arbitrary tensor products, so such a list misses a Moore spectrum at every remaining prime.
\end{proof}

\begin{corollary}\label{cor:words}
If $\operatorname{char}k\ne2$, every $\alpha\in GW(k)$ is the reduced stable motivic degree of an explicit pointed polynomial self-map of $\mathrm{SL}_2$: choose a diagonal presentation $\alpha=\sum_j\epsilon_j\langle a_j\rangle$ with $\epsilon_j\in\{1,-1\}$ and take $g\mapsto\prod_j D_{a_j}g^{\epsilon_j}D_{a_j}^{-1}$.
\end{corollary}

Over a perfect field of characteristic different from two these words represent every pointed unstable $\mathbb A^1$-homotopy class as well. Indeed the first-column equivalence and Morel's degree isomorphism for the punctured plane~\cite[Corollary 3.7]{Morel} identify the unstable classes with $GW(k)$ by the same degree. A word of rank $r=\sum_j\epsilon_j$ becomes pointed homotopic to $g\mapsto g^r$ over the finite multiquadratic extension adjoining the square roots of its parameters, by the elementary paths above.

\begin{theorem}[Polynomial witnesses for missing real tests]\label{th:clopen}
Let $U\subset X$ be nonempty and clopen and let $p$ be an odd prime. There is a pointed polynomial self-map of $\mathrm{SL}_2$ inducing the identity on the integral motive and an unstable étale equivalence, with real degree $p^a$ on $U$ and $1$ elsewhere for some $a\ge2$. Its reduced stable cofiber corresponds to the suspension of the mod-$p^a$ Moore spectrum extended by zero from $U$. In particular the prime-by-prime necessity in Corollary~\ref{cor:tests} already holds on these maps.
\end{theorem}
\begin{proof}
Use a common finite list $a_1,\ldots,a_m$ of sign tests determining $U$, including $-1$ so $m\ge1$. Sum
$\prod_{j=1}^m(1+\epsilon_j\langle a_j\rangle)$ over the realized sign patterns in $U$ and denote the sum by $B$. Each product has rank zero because the sign at $-1$ is negative. Its signature is $2^m$ on its own pattern and zero elsewhere. Choose $a\ge2$ with $p^a\equiv1\pmod{2^m}$. Apply Corollary~\ref{cor:words} to
\[
 1+\frac{p^a-1}{2^m}B.
\]
Its rank is one, so the preceding homotopy and the motive splitting apply. The stalk calculation follows from the signatures. Since all the maps are scalar on the sphere stalks, the clopen description identifies their cofibers, proving the claim.
\end{proof}

\begin{theorem}[Least degree for prescribed windings]\label{th:wind}
Let $k$ be a number field with at least one real place. For prescribed integers $r$ and $(d_v)_{v\text{ real}}$ there is a pointed polynomial self-map of $\mathrm{SL}_2$ of complex degree $r$ and real degrees $d_v$ if and only if $d_v\equiv r\pmod2$ at every place. It can be chosen of polynomial degree at most $\max(|r|,\max_v|d_v|)$. If $|r|\le\max_v|d_v|$, this bound is optimal. In particular the minimum for prescribed odd windings and identity on the motive is $\max_v|d_v|$.
\end{theorem}
\begin{proof}
Necessity follows from rank and signatures. Let $m$ be the displayed maximum. Choose $m$ signs $\epsilon_j$ summing to $r$, and for each $v$ choose $m$ signs $s_{vj}$ summing to $d_v$. By weak approximation choose $a_j$ of sign $\epsilon_j s_{vj}$ at $v$ for all $v$. The word in Corollary~\ref{cor:words} works. Each factor has entries linear in the four coordinates since inversion is linear on $\mathrm{SL}_2$. The empty product is the constant identity element.

For the lower bound, polynomial degree means the least maximum of the total degrees of polynomial representatives of the entries. Restrict at $v$ to the rotation circle, and identify the nonzero first column with a complex number. This computes the winding since first-column projection on real points has contractible fibres. Entries of degree at most $D$ give a Laurent polynomial $z^{-D}P(z)$ on the circle with $\deg P\le2D$ and no zero there. Its winding is the number of zeros of $P$ in the disk counted with multiplicity minus $D$, hence has absolute value at most $D$.
\end{proof}

For rank one a second useful formula isolates the individual places. Choose $a_v$ negative only at $v$ and multiply $g$ by the words
$[g(D_{a_v}g^{-1}D_{a_v}^{-1})]^{(d_v-1)/2}$. Each correction has winding $d_v-1$ at $v$, zero elsewhere and is null after a common multiquadratic extension.

\subsection*{Open question}
For rank $r$ with $|r|>\max_v |d_v|$, what is the least polynomial degree of a map realizing these data? Restriction to the real rotation circles no longer certifies optimality of the word construction.

\end{document}